\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=.92in,bottom=.90in,left=1.04in,right=1.04in,headheight=14pt,headsep=14pt,footskip=27pt]{geometry}
\usepackage{xcolor,tikz,caption,titlesec,fancyhdr,placeins}
\definecolor{ink}{HTML}{213744}
\definecolor{sea}{HTML}{17696D}
\definecolor{ice}{HTML}{EEF4F3}
\definecolor{match}{HTML}{DDE4E5}
\definecolor{amber}{HTML}{9B4F18}
\tikzset{axis/.style={draw=ink!70,line width=.36pt},gridline/.style={draw=ink!17,line width=.28pt}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.55em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{ink}}{\thesubsection}{.55em}{}
\pdftrailerid{}
\usepackage[hidelinks]{hyperref}
\newcommand{\papertitle}{What unsigned transfer data can determine about a chiral index}
\newcommand{\byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={What unsigned transfer data can determine about a chiral index},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}\newcommand{\I}{\mathrm I}
\newcommand{\radar}{\mathcal R}\newcommand{\cardset}{\mathcal N}
\DeclareMathOperator{\ind}{ind}\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\wind}{wind}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title{\papertitle}
\author{\byline\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
{\setlength{\parindent}{0pt}
{\small\sffamily\bfseries\color{sea} MATHEMATICAL PHYSICS}\par\vspace{9pt}
{\fontsize{23}{26}\selectfont\bfseries\color{ink}\raggedright\hyphenpenalty=10000\papertitle\par}\vspace{9pt}
{\sffamily\byline\par}\vspace{2pt}
{\small EQP.ai research laboratory\par}\vspace{11pt}
{\color{sea}\hrule height .8pt}\vspace{7pt}}
\begin{abstract}
A zero-energy transfer matrix in a chiral wire can have singular values on either side of one. What can be learned when the signs of their logarithms are discarded? We give the observer the entire unsigned interval array together with exact joint laws involving any prescribed number of labelled cells. The one-cell determinant drift restricts the edge index to cardinalities of subsets of the unsigned Lyapunov exponents. This restriction is pairwise sharp: for each finite observation order, any two compatible sign assignments with different counts occur in two mixing, gapped laws indistinguishable at that order, even conditional on the array. Three channels per sublattice are necessary and sufficient. For a fixed triple of unsigned rates we give matching worst-case record orders under joint spectral-gap and exponential-dichotomy promises. Without the array, two channels suffice for a sharp inverse-gap obstruction. For planar Hall media at fixed range and orbital count, suspension gives an inverse-gap lower bound and a polynomial path expansion gives an upper bound within one logarithm.
\end{abstract}

\section{A wire with two possible edge counts}

Consider a wire with three channels on either sublattice. Suppose the absolute values of the signed asymptotic rates of transfer are $0.1,0.2,0.3$ per cell, and the logarithmic volume change per cell averages to zero. There are two possibilities. The fastest channel may expand as the other two contract, or it may contract as the other two expand. In the first case two independent zero modes decay from the right half-line boundary, in the second just one. The arithmetic does not explain why either answer should remain possible once the coefficients of the wire can also be inspected. Nor does it address the information in a short interval that disappears on taking a Lyapunov limit.

We construct wires in which the ambiguity survives \emph{both} kinds of additional information. The observer may have the unsigned singular logarithms for all finite intervals of the very sample being inspected, and may inspect up to a prescribed number of labelled cells. Indistinguishability means equality of laws for each selected tuple together with the same full array; it does not mean that the two labelled samples coincide site by site. The input is exact information about laws, not a finite set of experimental samples. The allowed number of sites is fixed before constructing the two media. No single pair of different laws agrees at all finite orders.

\paragraph{Conventions.}
The chiral grading and the positive direction of the lattice are fixed throughout. On two copies of $\ell^2(\Z;\C^d)$ put
\begin{equation}\label{wire}
 H=\begin{pmatrix}0&Q^*\\Q&0\end{pmatrix},\qquad
 (Qv)_n=B_nv_{n+1}-D_nv_n,\qquad A_n=B_n^{-1}D_n .
\end{equation}
Here $B_n,D_n$ are invertible. We use bounded Hamiltonians, stationary ergodic coefficient laws, and assume $\log^+\|A_0^{\pm1}\|$ integrable. A labelled cell record is the \emph{pair} $(B_n,D_n)$ in a common orbital basis. The order-$k$ data consist of the exact joint distribution of every tuple of at most $k$ distinct records, with arbitrary separations. An entire tuple includes all entries and functions of the matrices, not just their multilinear moments. The half-line is $\{0,1,\ldots\}$, and $\nu=\ind Q_{\rm R}$, where the subscript denotes compression. A spectral-gap promise $\Delta>0$ means $\dist(0,\sigma(H))\ge\Delta$.

For $I=[a,b)\subset\Z$ define
\begin{equation}\label{radar}
 \Phi(b,a)=A_{b-1}\cdots A_a,\qquad
 \radar_I=\big\{\,|\log\sigma_j(\Phi(b,a))|:1\le j\le d\,\big\}.
\end{equation}
The braces indicate a multiset; no persistent channel labels are recorded. The radial array $\radar=(\radar_I)_{a<b}$ is given jointly, not merely as the law of each entry. Dividing the entries for $[0,N)$ by $N$ recovers the multiset of absolute Lyapunov exponents in the almost-sure limit. No channel labelling across intervals is required. Write $\Phi(a,b)=\Phi(b,a)^{-1}$ and $\Phi(a,a)=\I$. In the adjoint equation set $w_n=B_{n-1}^*u_{n-1}$. Then $D_n^*u_n=w_n$ gives $w_{n+1}=A_n^{-*}w_n$, where $M^{-*}=(M^*)^{-1}$. Thus in these coordinates the two transfer blocks have logarithms $\log\sigma_j$ and $-\log\sigma_j$, as in Graf and Shapiro \cite{graf}. Our examples have unitary $B_n$. This interpretation does not identify the array with a full scattering measurement: a reflection matrix can distinguish information that a transmission magnitude loses \cite{fulga}.

\paragraph{Main result.}
Let $u=(u_1,\ldots,u_d)$ be a list of positive numbers, with multiplicities, and write
\begin{equation}\label{subset}
 s=\E\log|\det A_0|,\qquad
 \cardset(u,s)=\left\{|S|:S\subseteq\{1,\ldots,d\},\
            \sum_{i\in S}u_i=\frac{\sum_i u_i-s}{2}\right\}.
\end{equation}

\begin{theorem}[Pairwise index ambiguity]\label{ambiguity}
For a wire \eqref{wire} with a bulk spectral gap and nonzero Lyapunov exponents of absolute values $u$, one has $\nu\in\cardset(u,s)$ almost surely. In particular, a singleton set identifies the index from the unsigned rates and the one-cell law alone.

Conversely, take two signed lists with common absolute list $u$ and common signed sum $s$, but different counts of negative entries. For every integer $k\ge1$ there exist two stationary mixing laws of real wires \eqref{wire} with those signed Lyapunov spectra and indices almost surely. They admit a common renewal geometry and the same array \eqref{radar} on that geometry. Conditional on the entire geometry and array, all labelled record laws through order $k$ coincide. At each fixed $k$ there is a positive common gap for every realization. The coefficient and inverse-coefficient norms are bounded independently of $k$ for fixed lists.
\end{theorem}

This is a worst-case characterization at fixed rates and determinant drift. We do not prescribe the rest of the one-cell law in the converse. Distinct solutions $S$ of a common cardinality do not change the index.

\begin{proof}[Proof of necessity]
Cutting one bond makes $Q$ a direct sum of two compressions modulo finite rank. The gap makes $Q$ invertible on the whole line, so the compressions are Fredholm. Since $D_0^*u_0=0$ is the adjoint boundary equation, forward recursion gives $\ker Q_{\rm R}^*=0$. Solutions of $Q_{\rm R}v=0$ correspond to initial conditions evolved by $\Phi$. At a regular point of the multiplicative ergodic theorem, in the absence of zero exponents an initial vector is square summable forward precisely when it lies in the negative-exponent filtration. This gives the negative count, the transfer-index formula of \cite[Theorem 3]{graf} in our direction convention. Write $\gamma_1,\ldots,\gamma_d$ for the signed Lyapunov exponents, ordered so that $|\gamma_j|=u_j$. Taking the determinant of $\Phi(N,0)$ gives
\[
 \sum_j\gamma_j=\lim_{N\to\infty}\frac1N\log|\det\Phi(N,0)|
 =\lim_{N\to\infty}\frac1N\sum_{n=0}^{N-1}\log|\det A_n|=s
\]
almost surely. Subtracting twice the sum of the unsigned rates assigned a negative sign gives \eqref{subset}.
\end{proof}

For $d\le2$, the empty and full subsets have strictly extremal sums; all other possible tied subsets have equal size. For $d=3$, a tie between different cardinalities must be between a singleton and its two-element complement, since the rates are positive. Consequently the ambiguous triples are precisely $\{a,b,a+b\}$ with $a,b>0$ and $s=0$, and the two counts are $1,2$. Repetitions are permitted but not required. A useful deterministic error rule follows as well. If each unsigned rate is known within $\epsilon$ after matching, and $s$ within $\epsilon_s$, retain sign assignments whose predicted sum differs from the measured drift by at most $d\epsilon+\epsilon_s$. If the retained set is nonempty and all its members have one count, that count is certified. An empty set signals inconsistent data or error bounds. The rule need not resolve a near resonance.

The finite examples in Figure~\ref{fig:intervals} separate the loss of signs from any loss of interval data.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\sffamily\footnotesize,text=ink},line cap=round,line join=round]
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\footnotesize] at (0.1,4.6) {A. Three channels};
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (0.1,4.16) {Indices $2\leftrightarrow 1$};
\fill[match] (1.06,0) rectangle (1.133,0.073);
\fill[match] (1.06,0.073) rectangle (1.206,0.146);
\fill[match] (1.06,0.146) rectangle (1.279,0.219);
\fill[match] (1.06,0.219) rectangle (1.352,0.292);
\fill[match] (1.06,0.292) rectangle (1.425,0.365);
\fill[match] (1.06,0.365) rectangle (1.498,0.438);
\fill[match] (1.279,0.438) rectangle (1.571,0.511);
\fill[sea] (1.06,0.438) rectangle (1.279,0.511);
\fill[match] (1.279,0.511) rectangle (1.644,0.584);
\fill[sea] (1.06,0.511) rectangle (1.279,0.584);
\fill[match] (1.279,0.584) rectangle (1.717,0.657);
\fill[sea] (1.06,0.584) rectangle (1.279,0.657);
\fill[match] (1.279,0.657) rectangle (1.79,0.73);
\fill[sea] (1.06,0.657) rectangle (1.279,0.73);
\fill[match] (1.279,0.73) rectangle (1.863,0.803);
\fill[sea] (1.06,0.73) rectangle (1.279,0.803);
\fill[match] (1.279,0.803) rectangle (1.936,0.876);
\fill[sea] (1.06,0.803) rectangle (1.279,0.876);
\fill[match] (1.717,0.876) rectangle (2.009,0.949);
\fill[sea] (1.06,0.876) rectangle (1.717,0.949);
\fill[match] (1.717,0.949) rectangle (2.082,1.022);
\fill[sea] (1.06,0.949) rectangle (1.717,1.022);
\fill[match] (1.717,1.022) rectangle (2.155,1.095);
\fill[sea] (1.06,1.022) rectangle (1.717,1.095);
\fill[match] (1.717,1.095) rectangle (2.228,1.168);
\fill[sea] (1.06,1.095) rectangle (1.717,1.168);
\fill[match] (1.717,1.168) rectangle (2.301,1.241);
\fill[sea] (1.06,1.168) rectangle (1.717,1.241);
\fill[match] (1.717,1.241) rectangle (2.374,1.314);
\fill[sea] (1.06,1.241) rectangle (1.717,1.314);
\fill[match] (2.155,1.314) rectangle (2.447,1.387);
\fill[sea] (1.06,1.314) rectangle (2.155,1.387);
\fill[match] (2.155,1.387) rectangle (2.52,1.46);
\fill[sea] (1.06,1.387) rectangle (2.155,1.46);
\fill[match] (2.155,1.46) rectangle (2.593,1.533);
\fill[sea] (1.06,1.46) rectangle (2.155,1.533);
\fill[match] (2.155,1.533) rectangle (2.666,1.606);
\fill[sea] (1.06,1.533) rectangle (2.155,1.606);
\fill[match] (2.155,1.606) rectangle (2.739,1.679);
\fill[sea] (1.06,1.606) rectangle (2.155,1.679);
\fill[match] (2.155,1.679) rectangle (2.812,1.752);
\fill[sea] (1.06,1.679) rectangle (2.155,1.752);
\fill[match] (2.155,1.752) rectangle (2.885,1.825);
\fill[sea] (1.06,1.752) rectangle (2.155,1.825);
\fill[match] (2.593,1.825) rectangle (2.958,1.898);
\fill[sea] (1.06,1.825) rectangle (2.593,1.898);
\fill[match] (2.593,1.898) rectangle (3.031,1.971);
\fill[sea] (1.06,1.898) rectangle (2.593,1.971);
\fill[match] (2.593,1.971) rectangle (3.104,2.044);
\fill[sea] (1.06,1.971) rectangle (2.593,2.044);
\fill[match] (2.593,2.044) rectangle (3.177,2.117);
\fill[sea] (1.06,2.044) rectangle (2.593,2.117);
\fill[match] (2.593,2.117) rectangle (3.25,2.19);
\fill[sea] (1.06,2.117) rectangle (2.593,2.19);
\fill[match] (2.593,2.19) rectangle (3.323,2.263);
\fill[sea] (1.06,2.19) rectangle (2.593,2.263);
\fill[match] (3.104,2.263) rectangle (3.396,2.336);
\fill[sea] (1.06,2.263) rectangle (3.104,2.336);
\fill[match] (3.104,2.336) rectangle (3.469,2.409);
\fill[sea] (1.06,2.336) rectangle (3.104,2.409);
\fill[match] (3.104,2.409) rectangle (3.542,2.482);
\fill[sea] (1.06,2.409) rectangle (3.104,2.482);
\fill[match] (3.104,2.482) rectangle (3.615,2.555);
\fill[sea] (1.06,2.482) rectangle (3.104,2.555);
\fill[match] (3.104,2.555) rectangle (3.688,2.628);
\fill[sea] (1.06,2.555) rectangle (3.104,2.628);
\fill[match] (3.104,2.628) rectangle (3.761,2.701);
\fill[sea] (1.06,2.628) rectangle (3.104,2.701);
\fill[match] (3.104,2.701) rectangle (3.834,2.774);
\fill[sea] (1.06,2.701) rectangle (3.104,2.774);
\fill[match] (3.542,2.774) rectangle (3.907,2.847);
\fill[sea] (1.06,2.774) rectangle (3.542,2.847);
\fill[match] (3.542,2.847) rectangle (3.98,2.92);
\fill[sea] (1.06,2.847) rectangle (3.542,2.92);
\fill[match] (3.542,2.92) rectangle (4.053,2.993);
\fill[sea] (1.06,2.92) rectangle (3.542,2.993);
\fill[match] (3.542,2.993) rectangle (4.126,3.066);
\fill[sea] (1.06,2.993) rectangle (3.542,3.066);
\fill[match] (3.542,3.066) rectangle (4.199,3.139);
\fill[sea] (1.06,3.066) rectangle (3.542,3.139);
\fill[match] (3.542,3.139) rectangle (4.272,3.212);
\fill[sea] (1.06,3.139) rectangle (3.542,3.212);
\fill[match] (4.053,3.212) rectangle (4.345,3.285);
\fill[sea] (1.06,3.212) rectangle (4.053,3.285);
\fill[match] (4.053,3.285) rectangle (4.418,3.358);
\fill[sea] (1.06,3.285) rectangle (4.053,3.358);
\fill[match] (4.053,3.358) rectangle (4.491,3.431);
\fill[sea] (1.06,3.358) rectangle (4.053,3.431);
\fill[match] (4.053,3.431) rectangle (4.564,3.504);
\fill[sea] (1.06,3.431) rectangle (4.053,3.504);
\fill[match] (4.053,3.504) rectangle (4.637,3.577);
\fill[sea] (1.06,3.504) rectangle (4.053,3.577);
\fill[match] (4.053,3.577) rectangle (4.71,3.65);
\fill[sea] (1.06,3.577) rectangle (4.053,3.65);
\draw[axis] (1.06,0) -- (4.71,0);
\draw[axis] (1.06,0) -- (1.06,3.65);
\draw[axis] (1.0965,0) -- (1.0965,-0.075);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (1.0965,-0.11) {0};
\draw[axis] (2.8485,0) -- (2.8485,-0.075);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (2.8485,-0.11) {24};
\draw[axis] (4.6735,0) -- (4.6735,-0.075);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (4.6735,-0.11) {49};
\draw[axis] (1.06,0.0365) -- (0.985,0.0365);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.95,0.0365) {1};
\draw[axis] (1.06,1.7885) -- (0.985,1.7885);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.95,1.7885) {25};
\draw[axis] (1.06,3.6135) -- (0.985,3.6135);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.95,3.6135) {50};
\node[font=\sffamily\scriptsize,inner sep=1pt] at (2.885,-0.51) {Start cell $a$};
\node[font=\sffamily\scriptsize,inner sep=1pt,rotate=90] at (0.3,1.825) {End $b$};
\node[font=\sffamily\scriptsize,inner sep=1pt] at (4.199,1.2045) {\bfseries 949};
\node[font=\sffamily\scriptsize,inner sep=1pt] at (4.199,0.803) {differ};
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\footnotesize] at (6.8,4.6) {B. Six channels};
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (6.8,4.16) {Indices $3\leftrightarrow 2$};
\fill[match] (7.76,0) rectangle (7.833,0.073);
\fill[match] (7.76,0.073) rectangle (7.906,0.146);
\fill[match] (7.76,0.146) rectangle (7.979,0.219);
\fill[match] (7.76,0.219) rectangle (8.052,0.292);
\fill[match] (7.906,0.292) rectangle (8.125,0.365);
\fill[sea] (7.76,0.292) rectangle (7.906,0.365);
\fill[match] (7.906,0.365) rectangle (8.198,0.438);
\fill[sea] (7.76,0.365) rectangle (7.906,0.438);
\fill[match] (7.906,0.438) rectangle (8.271,0.511);
\fill[sea] (7.76,0.438) rectangle (7.906,0.511);
\fill[match] (7.906,0.511) rectangle (8.344,0.584);
\fill[sea] (7.76,0.511) rectangle (7.906,0.584);
\fill[match] (7.906,0.584) rectangle (8.417,0.657);
\fill[sea] (7.76,0.584) rectangle (7.906,0.657);
\fill[match] (7.906,0.657) rectangle (8.49,0.73);
\fill[sea] (7.76,0.657) rectangle (7.906,0.73);
\fill[match] (7.906,0.73) rectangle (8.563,0.803);
\fill[sea] (7.76,0.73) rectangle (7.906,0.803);
\fill[match] (7.906,0.803) rectangle (8.636,0.876);
\fill[sea] (7.76,0.803) rectangle (7.906,0.876);
\fill[match] (8.198,0.876) rectangle (8.709,0.949);
\fill[sea] (7.76,0.876) rectangle (8.198,0.949);
\fill[match] (8.198,0.949) rectangle (8.782,1.022);
\fill[sea] (7.76,0.949) rectangle (8.198,1.022);
\fill[match] (8.198,1.022) rectangle (8.855,1.095);
\fill[sea] (7.76,1.022) rectangle (8.198,1.095);
\fill[match] (8.198,1.095) rectangle (8.928,1.168);
\fill[sea] (7.76,1.095) rectangle (8.198,1.168);
\fill[match] (8.782,1.168) rectangle (9.001,1.241);
\fill[sea] (7.76,1.168) rectangle (8.782,1.241);
\fill[match] (8.782,1.241) rectangle (9.074,1.314);
\fill[sea] (7.76,1.241) rectangle (8.782,1.314);
\fill[match] (8.782,1.314) rectangle (9.147,1.387);
\fill[sea] (7.76,1.314) rectangle (8.782,1.387);
\fill[match] (8.782,1.387) rectangle (9.22,1.46);
\fill[sea] (7.76,1.387) rectangle (8.782,1.46);
\fill[match] (8.782,1.46) rectangle (9.293,1.533);
\fill[sea] (7.76,1.46) rectangle (8.782,1.533);
\fill[match] (8.782,1.533) rectangle (9.366,1.606);
\fill[sea] (7.76,1.533) rectangle (8.782,1.606);
\fill[match] (8.782,1.606) rectangle (9.439,1.679);
\fill[sea] (7.76,1.606) rectangle (8.782,1.679);
\fill[match] (8.782,1.679) rectangle (9.512,1.752);
\fill[sea] (7.76,1.679) rectangle (8.782,1.752);
\fill[match] (8.782,1.752) rectangle (9.585,1.825);
\fill[sea] (7.76,1.752) rectangle (8.782,1.825);
\fill[match] (9.074,1.825) rectangle (9.658,1.898);
\fill[sea] (7.76,1.825) rectangle (9.074,1.898);
\fill[match] (9.074,1.898) rectangle (9.731,1.971);
\fill[sea] (7.76,1.898) rectangle (9.074,1.971);
\fill[match] (9.074,1.971) rectangle (9.804,2.044);
\fill[sea] (7.76,1.971) rectangle (9.074,2.044);
\fill[match] (9.074,2.044) rectangle (9.877,2.117);
\fill[sea] (7.76,2.044) rectangle (9.074,2.117);
\fill[match] (9.731,2.117) rectangle (9.95,2.19);
\fill[sea] (7.76,2.117) rectangle (9.731,2.19);
\fill[match] (9.731,2.19) rectangle (10.023,2.263);
\fill[sea] (7.76,2.19) rectangle (9.731,2.263);
\fill[match] (9.731,2.263) rectangle (10.096,2.336);
\fill[sea] (7.76,2.263) rectangle (9.731,2.336);
\fill[match] (9.731,2.336) rectangle (10.169,2.409);
\fill[sea] (7.76,2.336) rectangle (9.731,2.409);
\fill[match] (9.731,2.409) rectangle (10.242,2.482);
\fill[sea] (7.76,2.409) rectangle (9.731,2.482);
\fill[match] (9.731,2.482) rectangle (10.315,2.555);
\fill[sea] (7.76,2.482) rectangle (9.731,2.555);
\fill[match] (9.731,2.555) rectangle (10.388,2.628);
\fill[sea] (7.76,2.555) rectangle (9.731,2.628);
\fill[match] (9.731,2.628) rectangle (10.461,2.701);
\fill[sea] (7.76,2.628) rectangle (9.731,2.701);
\fill[match] (9.731,2.701) rectangle (10.534,2.774);
\fill[sea] (7.76,2.701) rectangle (9.731,2.774);
\fill[match] (10.023,2.774) rectangle (10.607,2.847);
\fill[sea] (7.76,2.774) rectangle (10.023,2.847);
\fill[match] (10.023,2.847) rectangle (10.68,2.92);
\fill[sea] (7.76,2.847) rectangle (10.023,2.92);
\fill[match] (10.023,2.92) rectangle (10.753,2.993);
\fill[sea] (7.76,2.92) rectangle (10.023,2.993);
\fill[match] (10.023,2.993) rectangle (10.826,3.066);
\fill[sea] (7.76,2.993) rectangle (10.023,3.066);
\fill[match] (10.68,3.066) rectangle (10.899,3.139);
\fill[sea] (7.76,3.066) rectangle (10.68,3.139);
\fill[match] (10.68,3.139) rectangle (10.972,3.212);
\fill[sea] (7.76,3.139) rectangle (10.68,3.212);
\fill[match] (10.68,3.212) rectangle (11.045,3.285);
\fill[sea] (7.76,3.212) rectangle (10.68,3.285);
\fill[match] (10.68,3.285) rectangle (11.118,3.358);
\fill[sea] (7.76,3.285) rectangle (10.68,3.358);
\fill[match] (10.68,3.358) rectangle (11.191,3.431);
\fill[sea] (7.76,3.358) rectangle (10.68,3.431);
\fill[match] (10.68,3.431) rectangle (11.264,3.504);
\fill[sea] (7.76,3.431) rectangle (10.68,3.504);
\fill[match] (10.68,3.504) rectangle (11.337,3.577);
\fill[sea] (7.76,3.504) rectangle (10.68,3.577);
\fill[match] (10.68,3.577) rectangle (11.41,3.65);
\fill[sea] (7.76,3.577) rectangle (10.68,3.65);
\draw[axis] (7.76,0) -- (11.41,0);
\draw[axis] (7.76,0) -- (7.76,3.65);
\draw[axis] (7.7965,0) -- (7.7965,-0.075);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (7.7965,-0.11) {0};
\draw[axis] (9.5485,0) -- (9.5485,-0.075);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (9.5485,-0.11) {24};
\draw[axis] (11.3735,0) -- (11.3735,-0.075);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (11.3735,-0.11) {49};
\draw[axis] (7.76,0.0365) -- (7.685,0.0365);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.65,0.0365) {1};
\draw[axis] (7.76,1.7885) -- (7.685,1.7885);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.65,1.7885) {25};
\draw[axis] (7.76,3.6135) -- (7.685,3.6135);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.65,3.6135) {50};
\node[font=\sffamily\scriptsize,inner sep=1pt] at (9.585,-0.51) {Start cell $a$};
\node[font=\sffamily\scriptsize,inner sep=1pt,rotate=90] at (7,1.825) {End $b$};
\node[font=\sffamily\scriptsize,inner sep=1pt] at (10.899,1.2045) {\bfseries 925};
\node[font=\sffamily\scriptsize,inner sep=1pt] at (10.899,0.803) {differ};
\fill[sea] (.37,-.98) rectangle (.57,-.80);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (0.68,-0.89) {Signed multisets differ};
\fill[match] (6.97,-.98) rectangle (7.17,-.80);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (7.28,-0.89) {Signed multisets agree};
\end{tikzpicture}
\caption{Exact comparison on two pairs of 50-cell paths constructed in Section~\ref{sec:controls}. Each colored square represents one of the 1,275 intervals $[a,b)$; white is outside the interval domain. The signed logarithm multisets differ on 949 intervals in A and 925 in B. Their absolute multisets agree on every interval in both panels. These counts describe the finite paths, not frequencies asserted for the stationary laws.}\label{fig:intervals}
\end{figure}

The construction below first realizes each sign pattern over complete renewal cycles. A change of frame then matches unsigned products even on intervals cut partway through a cycle. Sections~\ref{sec:recover} and~\ref{sec:plain} give the cost of orienting the data or omitting them, respectively. Section~\ref{sec:hall} addresses the related planar problem, where the bounds still differ by one logarithm.
\section{Realizing arbitrary compatible signs}
Pair the two lists at equal unsigned magnitudes. Let $C$ be the channels whose signs change and let $x_i$ denote the first signed list. Equal drifts imply $\sum_{i\in C}x_i=0$. In $\R^C$ write
\begin{equation}\label{flow}
 x|_C=\sum_{r=1}^h w_r(e_{i_r}-e_{j_r}),\qquad w_r>0,
 \quad x_{i_r}>0,\quad x_{j_r}<0 .
\end{equation}
One obtains such a list by repeatedly subtracting the smaller of a remaining positive mass and a remaining absolute negative mass. Each step exhausts at least one channel, the last step at least two, so $h\le |C|-1$. Let $Y_r$ be the coordinate permutation swapping $i_r,j_r$, and put $Y_{h+1}=Y_1$. Coordinates outside $C$ will always have $B_n=\I$, $D_n=\diag(e^{x_i})_{i\notin C}$, in direct sum with the following active part.

\paragraph{The cells of a cycle.}
Set $m=k+1$. Place in order a slab and a bridge for each $r=1,\ldots,h$. Every slab and every bridge has length $m$ except the last bridge, whose length is $m$ or $m+1$ with equal probability, independently each cycle. The shortest, mean and longest cycle lengths are
\[
 L_-=2hm,\qquad \bar L=2hm+\tfrac12,\qquad L_+=2hm+1 .
\]
On slab $r$ use $B_n=\I$, $D_n=F_r$ on $C$, where
\begin{equation}\label{slab}
 F_r=\exp\!\left((\bar L/m)w_r\diag(e_{i_r}-e_{j_r})\right),
 \qquad Y_rF_r^{-1}Y_r^{-1}=F_r .
\end{equation}
Let $G$ be the permutation group of $C$. On bridge $r$ of length $\ell$, take $D_n=\I$ and $B_n=W_n^{-1}$, so that the letters $W_n$ act as transfers. Choose the word uniformly subject to the condition that its product in propagation order $W_{\ell}\cdots W_1$ is
\begin{equation}\label{bridgeword}
 H_r=\begin{cases}
 \I &\text{in medium 0},\\
 Y_{r+1}Y_r^{-1} &\text{in medium 1}.
 \end{cases}
\end{equation}
Given the geometry, words in different bridges are chosen independently. Each $B_n$ is orthogonal. Since $\bar L/m\le 2h+1$, all coefficient and inverse-coefficient bounds are independent of $m$. Use the stationary version of the renewal process: the cycle containing a fixed origin has the size-biased length law and the offset in it is uniform.

For fixed $m$, each possible complete marked cycle is a word from a finite set. A Markov chain can remember that word and its current position, choosing a new word independently each time the previous word ends. All supported states communicate. The return times to the first site of any chosen word include its length and its length plus either of $L_-,L_+$, so their greatest common divisor is one. Thus the stationary chain is mixing, and so is the observed coefficient process. This gives no mixing rate uniform in $m$.

\paragraph{What a tuple of records sees.}
For $t<\ell$ specified positions of the bridge, each specified tuple of letters has $|G|^{\ell-t-1}$ completions: choose all remaining but one freely, then solve for the last letter, respecting its position in the product. The uniform conditional word law therefore induces the independent uniform distribution on each proper subset, whatever the product $H_r$. No $k$ queries can cover a whole bridge. Given the geometry, every tuple of at most $k$ records has the same law in the two media. This elementary ordered-product counting argument, also used in group product sharing \cite{desmedt}, does not assume commuting permutations.

\begin{lemma}[Cycle transfer and finite intervals]\label{frames}
With the same renewal geometry in the two media, the complete unsigned array is a common deterministic function of that geometry. On $C$ the two whole-cycle transfers measured at the start of slab 1 are respectively
\[
 T_0=\exp(\bar L\diag(x|_C)),\qquad T_1=Y_1T_0^{-*}Y_1^{-1}.
\]
\end{lemma}

\begin{proof}
In medium 0 every complete bridge acts as the identity. The slab products commute and \eqref{flow} gives the formula for $T_0$. At sites in and at both ends of slab $r$, choose frames $U_n=Y_r$. Across each bridge choose any deterministic permutation frames interpolating between the two prescribed ends. On $C$ define
\[
 \widetilde A_n=U_{n+1}A_n^{-*}U_n^{-1}.
\]
On a slab this is $F_r$ by \eqref{slab}. On a bridge $A_n=W_n$ is orthogonal and $W_n^{-*}=W_n$. Thus the transformed word has the required total $Y_{r+1}Y_r^{-1}$ and the transformation is a bijection between the two finite word spaces. It therefore gives precisely the intended conditional word law. Products telescope because $M\mapsto M^{-*}$ preserves multiplication order. For a full cycle the two end frames are $Y_1$, giving $T_1$. For \emph{each} interval the active singular values of the new product are the reciprocals of those of the old, up to order. The unchanged channels retain their singular values. Taking absolute logarithms yields equality of arrays under this coupling.

Equality under one coupling would not suffice to compare an array together with labelled observations. To see why it suffices here, fix the geometry and any interval. An incomplete bridge at either end contributes an orthogonal factor at that end in the active block. If the interval is wholly inside a bridge its active singular values are all one. All other bridges that occur are complete and their products are prescribed by \eqref{bridgeword}; every contributing slab is deterministic. Thus the singular values on $C$ are independent of the individual bridge letters, and the passive coordinates are deterministic as well. Since there are only countably many intervals, the whole array is the same deterministic function of geometry in both laws.
\end{proof}

By the renewal law of large numbers the number of complete cycles divided by the number of cells converges to $1/\bar L$. Norms and inverse norms of incomplete end products are bounded at fixed $m$, so they do not change limiting rates. Lemma~\ref{frames} gives exactly $x_i$ and $-x_i$ on $C$, and the direct summands give $x_i$ in both media off $C$. The limiting rate calibration uses the almost-sure frequency of the two cycle lengths; the uniform gap estimate below needs no frequency assumption. The conditional law of each queried tuple agrees even if the geometry and $\radar$ are supplied first. This includes adaptive queries: fix the independent random seed of a strategy. For each of the countably many possible sequences of queried sites, the event of taking that sequence and returning a specified transcript is a measurable condition on that tuple and the common side information. Summing over sequences gives equality in law. Nothing here conceals the result of reading a whole bridge if its two target products differ.

\paragraph{Why the examples are spectrally gapped.}
At the start of each cycle use the negative and positive coordinate spaces of the cycle product, and propagate them to each site, writing $E^s_n,E^u_n$ for the resulting splitting. The monomial transfers keep the two spaces orthogonal. In medium 0 a slab can only contract negative coordinates or expand positive ones; bridge prefixes only permute them and a complete bridge restores the original frame. Hence the restricted forward stable and backward unstable norms on partial cycles are at most one. In medium 1 the same fact follows by dualizing and applying the orthogonal frames, interchanging the expanding and contracting spaces on $C$. Complete cycles improve the bound by a factor
\[
 q=\max\left\{\max_{i\in C}e^{-\bar L|x_i|},\
                      \max_{i\notin C}e^{-L_-|x_i|}\right\}<1,
\]
where an empty term is omitted. An interval of length $n$ contains at least $\max(0,\lfloor n/L_+\rfloor-1)$ complete cycles. The sequence
\begin{equation}\label{majorant}
 d_n=q^{\max(0,\lfloor n/L_+\rfloor-1)},\qquad n\ge0,
\end{equation}
is therefore a summable common majorant for both restricted norms.

For clarity, let $P^s_n,P^u_n$ be the orthogonal projections and let $b_j=B_j^{-1}f_j$. The full-line solution of $Qv=f$ is
\begin{equation}\label{green}
 v_n=\sum_{j<n}\Phi(n,j+1)P^s_{j+1}b_j
       -\sum_{j\ge n}\Phi(n,j+1)P^u_{j+1}b_j .
\end{equation}
Invariance of the splitting gives $v_{n+1}=A_nv_n+b_n$ upon subtraction. The two sums are bounded on $\ell^2$ by convolution with \eqref{majorant}, with total bound $2\sum_{l\ge0}d_l$ since $B_j$ is unitary. A nonzero stable component of a homogeneous solution grows backwards and a nonzero unstable component grows forwards, by the restricted estimates in the opposite direction. Orthogonality rules out cancellation. Hence $Q$ is invertible, with an inverse bounded uniformly over all realizations at fixed $m$. The self-adjoint $H$ has the same inverse norm as $Q$. In particular the gap was proved directly, not inferred from nonzero asymptotic exponents. The boundary recursion and determinant argument in Section 1 now complete the proof of Theorem~\ref{ambiguity}.

\section{Recovery and its sharp scale}\label{sec:recover}
There are two different promises under which a single labelled interval determines the index. The gap criterion distinguishes any two differently indexed admissible extensions of a long common patch. The dichotomy criterion is more explicit: it counts singular values of a single product formed from labelled cells. Neither upper bound needs the unsigned array.

\begin{proposition}[Oriented interval]\label{oriented}
In \eqref{wire}, assume an invariant uniformly transverse stable--unstable splitting of stable dimension $r$, with stable-forward and unstable-backward restricted transfer norms at most $K e^{-\lambda \ell}$ on every interval of length $\ell\ge0$, where $K\ge1$ and $\lambda>0$. Assume a bulk spectral gap. If $n>\log K/\lambda$, precisely $r=\nu$ singular values of the oriented $\Phi(a+n,a)$ are below one and all others are above one.
\end{proposition}
\begin{proof}
Set $p=K e^{-\lambda n}<1$. On the $r$-plane of stable inputs the norm ratio is at most $p$. On the complementary unstable plane it is at least $p^{-1}$ by applying the inverse bound on its image. The two variational characterizations of singular values give at least $r$ values at most $p$ and at least $d-r$ at least $p^{-1}$. This also covers $r=0,d$ by omitting the empty estimate. The decay and boundary equations identify $r$ with the half-line index. The planes need not be orthogonal for the min--max argument. A relative gap between two singular values, as in domination \cite{bochi}, is not the absolute separation about one used here.
\end{proof}

\begin{proposition}[Common patch]\label{patch}
Let two bounded nearest-neighbor Hamiltonians on the line act on the same fixed finite-dimensional cell at each site, with the same chiral grading and equal sublattice dimensions. Assume they have a common lower spectral gap $\Delta$ and a common bound $J_b$ on the norm of each intercell block. Assign to a cell its onsite block and its forward bond. If the records of the two systems agree on $L\ge2$ consecutive cells and their right compression indices differ, then
\begin{equation}\label{patchbound}
 \Delta\le4J_b\sin\frac{\pi}{4(L-1)}\le\frac{\pi J_b}{L-1}.
\end{equation}
\end{proposition}
\begin{proof}
Splice the left medium to the right medium with a cut inside the common patch. Cutting the interface hopping gives a finite-rank perturbation. The index of its off-diagonal block is the sum of the left and right half-line indices. For each full-line medium its opposite compressions have indices summing to zero by the same finite-rank argument and bulk invertibility. The interface index is thus $\nu_{\rm right}-\nu_{\rm left}\ne0$. The off-diagonal block or its adjoint has nontrivial kernel, so the interface Hamiltonian $H_c$ has a normalized zero mode $\psi$.

Set the patch coordinates to $0,\ldots,L-1$. Let $\theta_j$ increase linearly from $0$ to $\pi/2$ there, constant off the patch, and put $\chi_1=\cos\theta,\ \chi_2=\sin\theta$. Because all patch bonds and sites agree and the appropriate multiplier vanishes at the far end, $H_i(\chi_i\psi)=H_c(\chi_i\psi)$ for each side $i$. The gaps and $\chi_1^2+\chi_2^2=1$ yield
\[
 \Delta^2\le\sum_{i=1}^2\|H_i\chi_i\psi\|^2
       =\sum_{i=1}^2\|[H_c,\chi_i]\psi\|^2 .
\]
Onsite terms commute. For either oriented shift in the two-component commutator, the coefficient norm is bounded by $J_b$ times the largest Euclidean difference of $(\cos\theta,\sin\theta)$ across one bond, which is $2\sin(\pi/[4(L-1)])$. Adding the norms of the two shifts and using $\sin u\le u$ proves \eqref{patchbound}.
\end{proof}

In particular, two ensembles with definite different indices cannot have the same interval distribution if $L-1>\pi J_b/\Delta$. The record spaces are standard Borel: sample their common patch law and conditionally draw a full configuration from each law over that patch. Almost surely the two configurations inherit their bulk gaps and coincide exactly on the patch, contradicting Proposition~\ref{patch}. This argument gives identifiability, not an algorithm to extend the patch. Related finite-volume estimates and gap-dependent localization lengths are known \cite{jtd,hastings}.
\subsection{A fixed triple that saturates the two promises}
Return to the triple from the introduction, $x=(3,-1,-2)/10$, with edges $1\to2$ and $1\to3$ of weights $1/10,2/10$. Each cycle has length $4m$ or $B=4m+1$. Since $\|D_n\|\le e$, $\|H\|\le J_0=1+e$ for all $m\ge2$. In \eqref{majorant} use $q_m=e^{-(4m+1/2)/10}$. Summing by blocks,
\[
 \sum_{n\ge0}d_n=B\left(2+\frac{q_m}{1-q_m}\right)<5B .
\]
The Green formula gives $\|Q^{-1}\|\le10B\le50m$. The actual gap also has an upper bound. Take a bridge of length $m$ with endpoints $a,a+m$, set
\[
 v_{a+j}=\sin(\pi j/m)\Phi(a+j,a)z,\qquad 0\le j\le m,
\]
for a unit vector $z$, and set $v=0$ elsewhere. The bridge is neutral and its transfers are unitary. The endpoint values vanish, so the only nonzero outputs of $Q$ are the $m$ first differences of the sine profile, in rotated frames. Their squared norm divided by $\|v\|^2$ is $4\sin^2(\pi/(2m))$, the Dirichlet sine eigenvalue. Thus
\begin{equation}\label{gapmatch}
 (50m)^{-1}\le \dist(0,\sigma(H))\le2\sin(\pi/(2m)).
\end{equation}
In particular it is not the asymptotic rates that tend to zero as the local agreement order grows.

For $0<\lambda\le2/25$ one has $q_m\le e^{-\lambda B}$. Replacing $\lfloor n/B\rfloor-1$ by $n/B-2$ bounds $d_n$ by $e^{2\lambda B}e^{-\lambda n}$. Thus a common prefactor $e^{10\lambda m}$ suffices. Rescale both wires by $J/J_0$ to impose $\|H\|\le J$, without altering any transfers. For every integer $m\ge2$ satisfying
\begin{equation}\label{integer}
 m\le\min\left\{\frac{J}{50(1+e)\Delta},\frac{\log K}{10\lambda}\right\}
\end{equation}
the pair satisfies both promises, yet $m-1$ arbitrary records do not suffice, even with the array supplied.

More precisely, over this rank-three bidiagonal class let the requisite order be the smallest order of all tuple laws (jointly with $\radar$) that separates every pair of different indices. Propositions~\ref{oriented} and~\ref{patch} bound it above by the smaller of $\lfloor\log K/\lambda\rfloor+1$ and $\lfloor\pi J/\Delta\rfloor+2$, since a labelled interval computes its oriented transfer and $J_b\le J$. Equation~\eqref{integer} bounds it below by any admissible $m$. Consequently its order is
\[
 \Theta\!\left(\min\{J/\Delta,\,(\log K)/\lambda\}\right)
\]
when that minimum grows and $0<\lambda\le2/25$. The constants are absolute in this regime. Both promises bound the system but need not be optimal for it. The integer estimates, not the asymptotic formula, apply when $K$ is close to one or the necessary number of sites is small.

\section{Records without radial side information}\label{sec:plain}
Removing the unsigned array changes the minimum channel count. In a scalar bidiagonal wire, $\gamma=\E\log|D_0/B_0|$; if it is nonzero the one-cell law gives the index. Two channels already allow a matching inverse-gap lower bound for arbitrary-cell laws.

\begin{proposition}[Two-channel pair]\label{twoch}
For each $m\ge2$ there are stationary mixing two-channel laws with indices $1$ and $2$, common bound $\|H\|\le3$, common gap at least $1/[19(m+1)]$, and identical cell laws through order $m-1$ at arbitrary sites, even given all markers. A fixed-length stationary version admits periodic representatives by onsite permutation conjugation.
\end{proposition}
\begin{proof}
Let $X$ interchange the channels. Place a marker at the start of each block. At the $j$-th marker use $D=F_j=\diag(a_j,b_j)$ with $a_j\in[1/4,1/3]$, $b_j\in[3/2,2]$, and elsewhere $D=\I$. Choose $B_n=X^{\beta_n}$, with the bits chosen uniformly and independently across blocks subject to the parity of each block being $\eta\in\{0,1\}$. We compare the two values of $\eta$. In the periodic-length version use length $m$, $F_j=F=\diag(1/4,2)$ and a stationary uniform marker phase. In the mixing version use independent lengths $m,m+1$ of positive probability and independent marker pairs, for instance a nondegenerate finite law in the indicated rectangle, and take the stationary renewal process. Independent amplitude marks change singular values of microscopic coefficients, not just the basis. Each proper subset of the bits in a block has the independent fair law. Thus all claimed tuple laws agree, conditional on all marker positions and even their amplitudes. For finite marks the finite-state renewal argument gives mixing. For general iid marker amplitudes in this rectangle, attach independent iid amplitude pairs to all sites and retain them only at the markers of the mixing bit process. This is a factor of a product of mixing processes, hence is again mixing.

The zero-energy transfer from one marker to the next is $T_j=X^\eta F_j$. In the even medium it is diagonal with one stable direction. In the odd medium adjacent products are diagonal with entries bounded above by $2/3$, and both directions are stable. For constant $F$ one has $(XF)^2=\frac12\I$. On the right the adjoint boundary kernel vanishes. It remains to give a uniform full-line gap.

At markers write the forced recurrence as $v_{j+1}=T_jv_j+g_j$, with subscripts here denoting marker values. Subsequent transfers inside a block act on each microscopic source by permutations, so Cauchy--Schwarz gives $\|g\|_2\le\sqrt M\,\|f\|_2$, $M=\sup\ell_j\le m+1$. In the even case the first coordinate can be summed forwards with kernel mass at most $(1-1/3)^{-1}$. The second is summed backwards with kernel mass bounded by $\sum_{l\ge1}(3/2)^{-l}=2$. Thus the coarse inverse norm is at most $2$. In the odd case a length-$2l$ product has norm at most $(2/3)^l$ and a length-$(2l+1)$ product at most $2(2/3)^l$. The forward sum has mass at most $9$. In either medium the stable/unstable estimates also exclude any nonzero two-sided square-summable homogeneous solution. At a site inside a block the propagated marker contributes at most $2$ times its norm. Partial sums of the sources on a block have $\ell^2$ operator norm at most $M$, by the row and column sum bounds for the scalar summation matrix. It follows that
\[
 \|v\|_2\le 2\sqrt M\,\|v_{\rm markers}\|_2+M\|f\|_2
             \le19M\|f\|_2 .
\]
This proves the gap. The half-line kernel count is unchanged by starting partway through a block, because all transfers are invertible. In the fixed-length model apply equal onsite permutations to both sublattices: start with the identity at each marker, transport the frame through the first $m-1$ permutation bonds, then reset it at the next marker. The marker diagonal stays fixed, the interiors remain identities, and the final bond is $X^\eta$.
\end{proof}

At fixed norm promise $J$, scale the binary Hamiltonian by $J/3$. Its gap is at least $J/[57(m+1)]$, while the two laws still agree through order $m-1$. Taking the largest admissible $m$ as $J/\Delta$ grows, then applying Proposition~\ref{patch} for the upper bound, gives sharp worst-case order $\Theta(J/\Delta)$ at bounded rank and nearest-neighbor range when the radial array is not supplied. The binary construction need not match its two unsigned spectra. Applying its two-channel threshold to the observation model of Theorem~\ref{ambiguity} would therefore give the wrong answer.

\section{A planar extension for Hall indices}\label{sec:hall}
We now ask about an integer Chern index rather than an edge count. Assume a bounded, stationary ergodic finite-range planar Hamiltonian with fixed orbital dimension, Fermi level zero and gap at least $\Delta$. Assign each onsite term and one orientation of each allowed bond to a cell. Take a positive horizontal orientation for bonds with nonzero horizontal displacement, and a fixed orientation for the remaining bonds. This convention matters when matching complete labelled records. No transfer array is given in the planar statement.

\begin{theorem}[Planar bounds]\label{hall}
For each sufficiently large ratio $J/\Delta$, there are two stationary ergodic planar media with norm at most $J$, gap at least $\Delta$, four orbitals per microscopic cell and range at most one in each coordinate. They have different Hall indices but identical local-record laws at every order $k<cJ/\Delta$, for an absolute $c>0$. The pair may depend on the ratio. For general fixed orbital dimension $d$ and range $R$ the requisite order is at most $O_{d,R}((J/\Delta)\log(2J/\Delta))$. The lower examples need not mix under all translations.
\end{theorem}

\subsection{A Chern pair from a two-channel wire}
Use the fixed-length representatives from Proposition~\ref{twoch}. Let $Q_\eta(x)$ be the Bloch matrix of one horizontal period, where $z=e^{ix}$ multiplies the coupling that crosses the period in the positive direction. In transverse momentum $t$ put
\begin{equation}\label{suspend}
 w(t)=\frac{1-\cos t}{2},\quad D_t=(1-w)Q_\eta(x)+w\I,\quad
 \mathcal H(x,t)=
 \begin{pmatrix}\sin t\,\I&D_t^*\\D_t&-\sin t\,\I\end{pmatrix}.
\end{equation}
There are four orbitals per microscopic planar cell, despite the horizontal Bloch period $m$. The trigonometric factors introduce at most one vertical step, and the wire had at most one horizontal step. The norm is bounded by an absolute constant. Let $g=1/(19m)$ be the lower wire gap. The square of \eqref{suspend} is block diagonal with $\sin^2t$ plus $D_t^*D_t$ or $D_tD_t^*$. If $|\sin t|\ge g/4$ this already gives the desired planar gap. Otherwise $\min(w,1-w)\le \sin^2t/2$. Since $\|Q_\eta-\I\|\le4$, $D_t$ is within $2\sin^2t$ of $Q_\eta$ on $\cos t\ge0$ and of $\I$ on $\cos t\le0$. Each reference has least singular value at least $g$, with $g\le1$. The planar gap is therefore at least $g/4$.

The Chern number in orientation $(x,t)$ with curvature $i\tr P[\partial_xP,\partial_tP]$ is $\wind\det Q_\eta=1+\eta$. This supercell Chern number is also the microscopic one: the microscopic trace per cell contributes $1/m$, while the horizontal position $mN+r$ (supercell coordinate $N$, intracell coordinate $0\le r<m$) contributes $m$ to the Bloch derivative. The remaining commutator with the diagonal intracell position changes the integrand by a transverse total derivative proportional to $\partial_t\tr(rP)$, whose period integral is zero. Here is the gluing calculation. For positive mass $\sin t$ projection of the negative subspace onto its lower component is invertible: a nonzero purely upper vector has positive expectation. The rank is half the dimension by the gap and by evaluation at the equator. Similarly projection onto the upper component trivializes the negative subspace on the negative-mass half. At a zero-mass boundary the invertibility of $D_t$ implies that both projections remain isomorphisms there. At either equator with polar factor $U$ of $D_t$, the orthonormal frames map a vector $y$ to $(-U^*y,y)/\sqrt2$ and $(y,-Uy)/\sqrt2$, respectively. The first is the second multiplied on the right by $-U^*$. For an orthonormal frame $V$ use the connection $i\,\tr(V^*dV)$. Passing from the second frame to the first adds $i\,d\log\det(-U^*)$. The positive-mass strip has boundary oriented along increasing $x$ at $t=0$ and decreasing $x$ at $t=\pi$. Its contribution minus the opposite frame thus gives $\wind\det U(0)-\wind\det U(\pi)$, with the windings taken in $x$; the second term vanishes. This is the elementary suspension in the dimensional hierarchy \cite{ryu}. To compute the first winding, eliminate the interior vectors in $Q_\eta(x)v=0$ using the invertibility of the forward bonds. The same constant invertible eliminations with inhomogeneous right sides leave a final $2\times2$ block proportional by invertible constant factors to $z\I-X^\eta F$. Hence $\det Q_\eta$ is a nonzero constant times $\det(z\I-X^\eta F)$. The argument principle counts one eigenvalue inside the unit disk for $F$, two for $XF$.

Figure~\ref{fig:cycle} shows this count for the fixed marker used in the periodic representatives.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\sffamily\footnotesize,text=ink},line cap=round,line join=round]
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\footnotesize] at (-1.55,1.86) {A. Even block: $F$};
\fill[ice] (0,0) circle (1.08cm);
\draw[sea,thin] (0,0) circle (1.08cm);
\draw[axis,->] (-1.55,0) -- (2.6,0);
\draw[axis,->] (0,-1.22) -- (0,1.4);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (0.1,1.4) {$\Im$};
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (2.67,0) {$\Re$};
\draw[ink] (-1.08,-0.055) -- (-1.08,0.055);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (-1.3,-0.13) {$-1$};
\draw[ink] (1.08,-0.055) -- (1.08,0.055);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (1.3,-0.13) {$1$};
\fill[ink] (0.27,0) circle (2.3pt);
\fill[ink] (2.16,0) circle (2.3pt);
\node[font=\sffamily\scriptsize,inner sep=1pt] at (0.05,-1.48) {$\{1/4,\ 2\}$: one inside};
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\footnotesize] at (4.8,1.86) {B. Odd block: $XF$};
\fill[ice] (6.35,0) circle (1.08cm);
\draw[sea,thin] (6.35,0) circle (1.08cm);
\draw[axis,->] (4.8,0) -- (8.95,0);
\draw[axis,->] (6.35,-1.22) -- (6.35,1.4);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (6.45,1.4) {$\Im$};
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (9.02,0) {$\Re$};
\draw[ink] (5.27,-0.055) -- (5.27,0.055);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (5.05,-0.13) {$-1$};
\draw[ink] (7.43,-0.055) -- (7.43,0.055);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (7.65,-0.13) {$1$};
\fill[ink] (5.58632,0) circle (2.3pt);
\fill[ink] (7.11368,0) circle (2.3pt);
\node[font=\sffamily\scriptsize,inner sep=1pt] at (6.4,-1.48) {$\{-1/\sqrt2,\ 1/\sqrt2\}$: two inside};
\end{tikzpicture}
\caption{Cycle multipliers in the complex plane for the fixed marker $F=\diag(1/4,2)$. Black dots are eigenvalues of the marker-to-marker transfer, not singular values. The shaded unit disk counts the roots contributing to $\wind\det Q_\eta$; the suspension has that same Chern number in the stated orientation.}\label{fig:cycle}
\end{figure}

There is a reason to randomize \eqref{suspend} \emph{after} forming the representative. Independently at every planar cell choose $\I$ or $X$ with equal probabilities and conjugate by that onsite permutation on both sublattices. Independently choose an iid positive amplitude in $[1,2]$ per cell and apply the congruence $H\mapsto AHA$, $A$ diagonal with those amplitudes. Along the linear interpolation from $\I$ to $A$, the inverse norm does not increase since $\|A_t^{-1}\|\le1$. The homotopy preserves the Hall integer, while changing hopping magnitudes rather than merely relabelling orbitals. The onsite permutations commute with the position operators, so leave the Hall pairing invariant as well. All norms remain absolutely bounded.

For any $k<m$ chosen planar records, choose a horizontal column residue modulo $m$ missing from their starting cells. A frame change constant in the vertical direction, identity at every marker, can place the exceptional permutation of the odd representative on the bond starting in that residue in each period. Indeed take the parity frame on the two intervals separated by this bond and the original exceptional bond, propagating from the identity at the marker. The onsite $F$, all constant vertical terms and scalar amplitudes are preserved. Every horizontal or diagonal difference then starts in the omitted residue by our record convention. Multiplying the iid fair onsite frames by the deterministic frame change leaves their joint distribution unchanged. Coupling the amplitudes identically proves equality of the entire selected tuple laws. Conditional on a fixed substrate phase the noise is finitely dependent (disjoint endpoint variables are independent). A uniform shift of the phase makes the law stationary and ergodic under lattice translations: the period-preserving translations are ergodic on the iid fields and a horizontal unit shift cycles the phases. The common marker phase does not become mixing by this averaging. Before the congruence, $\|\mathcal H\|\le |\sin t|+\|D_t\|\le4$; afterwards the norm is at most $16$ and the gap is still at least $1/(76m)$. Scaling by $J/16$ leaves both indices and all tuple-law equalities intact. Choosing $m=\lfloor J/(1216\Delta)\rfloor$ in the growing-ratio regime proves the lower bound of Theorem~\ref{hall}.

\subsection{Counting factors along a closed path}
Write $\tau$ for the expected trace per microscopic cell, so that $|\tau(T)|\le d\|T\|$ for a bounded covariant operator. We use the real-space integer pairing $2\pi i\,\tau(P[\partial_1P,\partial_2P])$, up to the common orientation, for $P=\mathbf1_{(-\infty,0)}(H)$ \cite{bvesb}. The spatial derivations can be taken as the generators of conjugation by $e^{itX_l}$, with $X_l$ the position in coordinate $l$. To determine the integer it is enough to approximate this trace with absolute error strictly less than $1/2$.

Let $h=H/J$, $\delta=\min(\Delta/J,1/2)$ and
\[
 Y=\frac{2h^2-(1+\delta^2)\I}{1-\delta^2},\qquad
 f(y)=\left(\frac{1+\delta^2+(1-\delta^2)y}{2}\right)^{-1/2}.
\]
Then $\sigma(Y)\subset[-1,1]$ and $h f(Y)=\operatorname{sgn}(H)$. For the Bernstein ellipse with parameter $\rho=1+\delta$, the real part of the affine argument of the square root is at least
\[
 \delta^2-\frac{(1-\delta^2)(\rho-1)^2}{4\rho}
 \ \ge\ \tfrac34\delta^2 .
\]
The analytic branch is bounded in modulus by $2/(\sqrt3\,\delta)$. Writing $y=(z+z^{-1})/2$, the Laurent coefficient integral on $|z|=\rho$ bounds the Chebyshev coefficients by $|c_j|\le C\delta^{-1}\rho^{-j}$ (absorb the constant-term normalization in $c_0$). Set
\[
 P_N=\tfrac12\left(\I-\sum_{j=0}^N c_j h T_j(Y)\right),
\]
a polynomial of degree at most $2N+1$ in $h$.

A derivative estimate is essential here. The terms $S_j=h T_j(Y)$ have norm at most one and propagation at most $(2j+1)R$. For $l=1,2$ decompose $e^{itX_l}S_je^{-itX_l}$ into Fourier modes of signed displacement $a$. Each coefficient has norm at most one by integration and vanishes for $|a|>(2j+1)R$. Hence $\|\partial_l S_j\|\le\sum_{|a|\le(2j+1)R}|a|\le C_R(j+1)^2$. Both the series and its derivative series converge in norm, giving the derivatives of $P$. As $\log(1+\delta)\ge c\delta$, the tails of the two series satisfy
\[
 \|P-P_N\|+\sum_l\|\partial_l(P-P_N)\|
       \le C_R\delta^{-4}e^{-c'\delta N},
\]
for absolute $c'>0$, by reserving half the decay to sum the polynomial weights. The same full sums bound the norms of $P_N$ and the derivatives of $P_N,P$ polynomially in $\delta^{-1}$. Replacing the three factors of the Chern trace one at a time and using the trace bound therefore gives an error at most $C_{d,R}\delta^{-p}e^{-c'\delta N}$ for an absolute finite $p$. Taking $N=\lceil C'_{d,R}\delta^{-1}\log(2/\delta)\rceil$ makes the error strictly below $1/2$.

The trace per cell of the polynomial expression expands into a finite sum of closed paths based there. Every path uses at most $3(2N+1)$ hopping or onsite factors. Each factor, including a reverse hopping written as an adjoint of its stored orientation, is read from one cell record. In the position basis differentiation multiplies the kernel of a polynomial by its endpoint displacement, so does not increase its path length. Products of these weights are deterministic for each path. Repeated visits cost no additional sites. Consequently all required expectations are determined by tuple laws of the indicated order. This completes the upper bound. The count concerns path length rather than the area of a disk of that radius. Polynomial estimators for topological invariants are established tools \cite{varjas}; constant accuracy for the projection alone is not constant accuracy for this differentiated trace. We do not close the remaining logarithm.

\section{Finite controls and scope}\label{sec:controls}
The constructions admit finite checks in which the preservation and loss of information can both be seen directly. Represent a monomial transfer by its endpoint permutation and the vector of logarithmic gains on input channels. Products then require only permutation composition and addition. For rational gains the interval calculation can be done exactly, without diagonalizing a floating-point matrix.

In the three-channel example take $m=3$ and four successive cycle extensions $0,1,1,0$. There are $50$ cells and $1{,}275$ nonempty intervals. The absolute logarithm multisets agreed on all intervals in a pair of sampled bridge-word realizations; the \emph{signed} multisets differed on $949$. The signed log singular values of the full 50-cell product, divided by 50, were $(-1/5,-1/10,3/10)$ and $(-3/10,1/10,1/5)$. In a second $50$-cell example with $m=2$, use five active coordinates with edges $1\to3$, $1\to4$, $2\to5$ of weights $1/20,1/10,1/5$, and a passive sixth coordinate of rate $1/7$. Its two negative counts were 3 and 2. All $1{,}275$ absolute multisets again agreed, but $925$ signed multisets differed. Here the four chosen cycle lengths average exactly the prescribed mean, so the counts from the complete sample agree with the infinite-law indices. The unchanged $1/7$ prevents interpreting this second calculation as a reversal of every channel. An enumeration over the length-three words of the permutation group on three letters found $36$ words in each of two different product sectors. All seven proper subsets of the positions had exactly equal marginals; the full-word supports were disjoint.

As a separate gap control, for the rank-three example with $m=2,4,8$ we periodically repeated a single short cycle, keeping the mixing construction's slab doses. On a mesh of 17 distinct phases in $[0,2\pi)$ the smallest observed singular values were $(0.09419,0.10325)$, $(0.07974,0.08535)$ and $(0.05502,0.05718)$ in the two media. These are \emph{upper} estimates on the gaps of those periodic representatives, not lower estimates for the random media. Calibrating the doses to a mean cycle length does not force the same per-cell exponents on a period made exclusively of short cycles.

For the binary example, all $92$ one-, two- and three-position marginals in two length-four blocks agreed, and all $32$ length-five words gave the stated permutation equivalence. At $m=24$, sampling 129 phase nodes including both $0$ and $2\pi$, the products of $m$ with the sampled minimum singular values were $0.65167$ and $0.21803$. A six-block control of lengths $3,4,3,4,4,3$ with variable marker amplitudes gave determinant windings $1$ and $2$. In the periodic planar model at $m=4$ the occupied-space determinant links on a $33\times33$ mesh gave Chern numbers $1$ and $2$ in the orientation of Section~\ref{sec:hall}. The planar check tests the periodic representatives, not a realization of the random planar congruence. None of these finite checks replaces the gap or index proofs.

Figure~\ref{fig:gap} displays the periodic wire samples from both control families on a scaled vertical axis.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\sffamily\footnotesize,text=ink},line cap=round,line join=round]
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\footnotesize] at (0.05,3.86) {A. Three-channel short cycle};
\node[font=\sffamily\scriptsize,inner sep=1pt,rotate=90] at (-0.32,1.425) {$m\,\widehat g$};
\draw[gridline] (0.66,0) -- (5.31,0);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.56,0) {0};
\draw[gridline] (0.66,0.7125) -- (5.31,0.7125);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.56,0.7125) {0.2};
\draw[gridline] (0.66,1.425) -- (5.31,1.425);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.56,1.425) {0.4};
\draw[gridline] (0.66,2.1375) -- (5.31,2.1375);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.56,2.1375) {0.6};
\draw[gridline] (0.66,2.85) -- (5.31,2.85);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (0.56,2.85) {0.8};
\draw[axis] (0.66,0) -- (5.31,0);
\draw[axis] (0.66,0) -- (0.66,2.85);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (1.435,-0.12) {2};
\fill[sea] (1.35,0.67113) circle (2.30pt);
\draw[amber,line width=.95pt] (1.456,0.67166) rectangle (1.584,0.79966);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (2.985,-0.12) {4};
\fill[sea] (2.9,1.13627) circle (2.30pt);
\draw[amber,line width=.95pt] (3.006,1.1523) rectangle (3.134,1.2803);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (4.535,-0.12) {8};
\fill[sea] (4.45,1.56796) circle (2.30pt);
\draw[amber,line width=.95pt] (4.556,1.56568) rectangle (4.684,1.69368);
\node[font=\sffamily\scriptsize,inner sep=1pt] at (2.985,-0.54) {Block parameter $m$};
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\footnotesize] at (6.65,3.86) {B. Two-channel parity block};
\node[font=\sffamily\scriptsize,inner sep=1pt,rotate=90] at (6.28,1.425) {$m\,\widehat g$};
\draw[gridline] (7.26,0) -- (11.91,0);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.16,0) {0};
\draw[gridline] (7.26,0.7125) -- (11.91,0.7125);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.16,0.7125) {0.2};
\draw[gridline] (7.26,1.425) -- (11.91,1.425);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.16,1.425) {0.4};
\draw[gridline] (7.26,2.1375) -- (11.91,2.1375);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.16,2.1375) {0.6};
\draw[gridline] (7.26,2.85) -- (11.91,2.85);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=east] at (7.16,2.85) {0.8};
\draw[axis] (7.26,0) -- (11.91,0);
\draw[axis] (7.26,0) -- (7.26,2.85);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (7.84125,-0.12) {3};
\fill[sea] (7.75625,2.55563) circle (2.30pt);
\draw[amber,line width=.95pt] (7.86225,0.69687) rectangle (7.99025,0.82487);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (9.00375,-0.12) {6};
\fill[sea] (8.91875,2.41481) circle (2.30pt);
\draw[amber,line width=.95pt] (9.02475,0.70589) rectangle (9.15275,0.83389);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (10.16625,-0.12) {12};
\fill[sea] (10.08125,2.35163) circle (2.30pt);
\draw[amber,line width=.95pt] (10.18725,0.71044) rectangle (10.31525,0.83844);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=north] at (11.32875,-0.12) {24};
\fill[sea] (11.24375,2.32158) circle (2.30pt);
\draw[amber,line width=.95pt] (11.34975,0.71272) rectangle (11.47775,0.84072);
\node[font=\sffamily\scriptsize,inner sep=1pt] at (9.585,-0.54) {Block parameter $m$};
\fill[sea] (.41,-1.03) circle (2.3pt);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (0.62,-1.03) {Medium 0 (even parity in B)};
\draw[amber,line width=.95pt] (6.93,-1.094) rectangle (7.058,-.966);
\node[font=\sffamily\scriptsize,inner sep=1pt,anchor=west] at (7.2,-1.03) {Medium 1 (odd parity in B)};
\end{tikzpicture}
\caption{Block parameter $m$ times the sampled minimum singular value, $m\,\widehat g$, for periodic representatives. Panel A uses 17 distinct phases; panel B samples 129 nodes including the repeated endpoint. Successive doublings of $m$ are equally spaced. The two symbols are offset horizontally at each $m$ for legibility; they are discrete observations, not fitted curves. A mesh minimum bounds the true periodic gap from above, not below. Neither panel estimates the gap distribution of the mixing media.}\label{fig:gap}
\end{figure}

The unsigned rates here describe the large-interval limit at zero energy. They are not all spectral data of a Hamiltonian or all scattering data of a sample. The matched laws in Theorem~\ref{ambiguity} need not have the same energy spectrum, finite-energy transmission, reflection phases or ground-state observables. Ensemble symmetries pairing rates within a single distribution \cite{xiao} differ from the two definite indices exhibited here. The spectral gap and the growth prefactor in our sharpness example vary with the number of hidden cells, so the result is consistent with ordinary finite-volume recovery. In two dimensions the upper estimate counts records along individual paths, not terms in an efficient numerical algorithm or samples needed to estimate a path expectation.

\FloatBarrier
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. OpenAI Astra 6.2 Ultra assisted with drafting, typesetting, preparation of figures from the supplied controls, and replay of the finite computations. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begingroup\small
\begin{thebibliography}{99}\setlength{\itemsep}{3pt}
\bibitem{graf} G.~M. Graf and J. Shapiro, The bulk-edge correspondence for disordered chiral chains, \emph{Commun. Math. Phys.} \textbf{363} (2018), 829--846, \arx{1801.09487}.
\bibitem{fulga} I.~C. Fulga, F. Hassler, A.~R. Akhmerov and C.~W.~J. Beenakker, Scattering formula for the topological quantum number of a disordered multi-mode wire, \emph{Phys. Rev. B} \textbf{83} (2011), 155429, \arx{1101.1749}.
\bibitem{desmedt} Y. Desmedt, J. Pieprzyk, R. Steinfeld and H. Wang, On secure multi-party computation in black-box groups, in \href{https://link.springer.com/book/10.1007/978-3-540-74143-5?page=2}{\emph{Advances in Cryptology--CRYPTO 2007}}, LNCS \textbf{4622} (2007), 591--612.
\bibitem{bochi} J. Bochi and N. Gourmelon, Some characterizations of domination, \emph{Math. Z.} \textbf{263} (2009), 221--231, \arx{0808.3811}.
\bibitem{jtd} L. Jezequel, C. Tauber and P. Delplace, Estimating bulk and edge topological indices in finite open chiral chains, \emph{J. Math. Phys.} \textbf{63} (2022), 121901, \arx{2203.17099}.
\bibitem{hastings} M.~B. Hastings, Classifying quantum phases with the torus trick, \emph{Phys. Rev. B} \textbf{88} (2013), 165114, \arx{1305.6625}.
\bibitem{ryu} S. Ryu, A.~P. Schnyder, A. Furusaki and A.~W.~W. Ludwig, Topological insulators and superconductors: ten-fold way and dimensional hierarchy, \emph{New J. Phys.} \textbf{12} (2010), 065010, \arx{0912.2157}.
\bibitem{bvesb} J. Bellissard, A. van Elst and H. Schulz-Baldes, The non-commutative geometry of the quantum Hall effect, \emph{J. Math. Phys.} \textbf{35} (1994), 5373--5451, \arx{cond-mat/9411052}.
\bibitem{varjas} D. Varjas, M. Fruchart, A.~R. Akhmerov and P.~M. Perez-Piskunow, Computation of topological phase diagram of disordered $\mathrm{Pb}_{1-x}\mathrm{Sn}_x\mathrm{Te}$ using the kernel polynomial method, \emph{Phys. Rev. Research} \textbf{2} (2020), \href{https://doi.org/10.1103/PhysRevResearch.2.013229}{013229}.
\bibitem{xiao} Z. Xiao, K. Kawabata, X. Luo, T. Ohtsuki and R. Shindou, Anisotropic topological Anderson transitions in chiral symmetry classes, \emph{Phys. Rev. Lett.} \textbf{131} (2023), 056301, \arx{2211.09999}.
\end{thebibliography}\endgroup
\end{document}